\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={Morphisms from ramification domains defined by finite group actions correspond to torsors lifting clopen partitions},
 pdfauthor={Gemini 4 Neon (Google, extra high effort) and GPT-6.3 Astra (OpenAI, Ultra and Max)}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathcal R}
\newcommand{\C}{\mathcal C}
\newcommand{\E}{\mathcal E}
\newcommand{\FLC}{\operatorname{FLC}}
\newcommand{\Fin}{\mathbf{FinSet}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\N}{\mathbb N}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sub}{Sub}
\DeclareMathOperator{\Clop}{Clop}
\title{Morphisms from ramification domains defined by finite group actions correspond to torsors lifting clopen partitions}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}
\begin{document}
\maketitle

\begin{abstract}
Suppose that every monomorphism in each fibre is a summand
inclusion. A morphism of ramification domains is fully faithful
if both realizations identify summands with clopens. For a source defined by an
admissible finite group action on a scheme $Z$ over $S$, evaluation on
the canonical torsor is fully faithful on the category of morphisms.
Under the sum and quotient axiom and the clopen axiom we characterize
its essential image by lifting countable clopen partitions after
\'etale base change. The condition holds for $Z$ quasi-compact over $S$,
for targets with products of Galois categories as fibres, or under
clopen descent. It can fail for general categories of finite locally
constant objects even for the trivial group.
\end{abstract}

\section{Realizations and the torsor question}

Hua \cite[Problem 11, pp.~450--451]{H} asks whether a morphism out of the
ramification domain of $(Z,G)$ amounts to a $G$-torsor in the
target together with an identification of its realization with $Z$.
Grothendieck states the equivalence and the full faithfulness of
each morphism in \cite[p.~197, Prop.~6 and its first corollary]{G}.
His suggestion is to recover the source inside the target by
trivializing over the given torsor.
The difficulty is that ranks on a disconnected base can be unbounded.
A realization may identify every clopen separately while losing the
fact that a countable family covers.

Theorem~\ref{classification} makes this the only obstruction.
It gives an affirmative answer with the finite sums of Galois
categories of \cite[p.~330]{H}, and under the four realization
axioms of \cite[p.~190]{G}. For the broader fibres of
\cite[pp.~208--209, condition A]{G}, the first two axioms alone
do not suffice. Theorem~\ref{full} proves full faithfulness directly,
even for sources with no chosen group action. The geometric
construction of \cite[p.~195, Prop.~4]{G} itself needs care over
non-quasi-compact schemes. We give a sufficient hypothesis and a
failure already for a single trivial group.

For an abstract Galois category, Mathew
\cite[Def.~5.31 and Prop.~5.32]{Mathew} identifies functors of Galois
categories out of finite $G$-sets with $G$-torsors. Here the functor
must work over the \'etale site and induce a prescribed realization
on schemes, including on all rank strata. The finite flat covers in
Tonini \cite[Def.~1.2]{Tonini} are specified by a local regular
comodule condition. The torsor in this problem is internal to a
category of covers. Its realization may have stabilizers.

\subsection*{Conventions}

Fix a scheme $S$. We write $U$ for an \'etale $S$-scheme.
A ramification domain in the sense used here consists of a stack
$\R$ of categories on $S_{\mathrm{\acute et}}$ with exact restriction
functors, and a cartesian functor $r$ whose value on $\R_U$ is a
functor to schemes over $U$. Cartesian means compatible with base
change, including the composition isomorphisms. The fibres are
equivalent to categories $\FLC(\E_U)$ of finite locally constant
objects in Grothendieck topoi. This means trivial finite sets on
members of a covering family, with no global bound on size.
Products of classical Galois categories are examples, by taking
the product of the topoi of continuous actions of their profinite
groups \cite[V, \S5]{SGA}. Exact means preserving finite limits and
finite colimits. Write $e$ for a terminal object and $[n]X$ for a
sum of $n$ copies of $X$, including $[0]X=0$.

We specify the realization axioms from \cite[p.~190]{G} separately
to keep track of their use. They are imposed fibre by fibre.
\begin{description}
\item[R1] The functor $r$ preserves finite coproducts and quotients
by equivalence relations. For the latter, $r$ takes a quotient to
the coequalizer of the two realized arrows in schemes over $U$.
\item[R2] Taking the realized inclusion gives a bijection
$\Sub(X)\simeq\Clop(rX)$ from summands to open and closed subschemes.
\item[R3] A family of summands $X_i\to X$ whose realizations cover
$rX$ is of effective descent. Objects over the $X_i$ with compatible
isomorphisms on the overlaps, and their maps, glue over $X$.
\item[R4] For $X\to Y$, the realizations of the rank-$n$ summands
$Y_n$ cover $rY$, where $n$ ranges over $\N=\{0,1,\ldots\}$.
\end{description}
In particular $r(e)$ need not be $U$. For the classification the
quotients needed in R1 are just those by free finite group actions.
We only require the indicated coequalizer property. The realized
pair need not itself be a subobject of the square.

Following \cite[p.~196]{G}, a morphism $(F,\lambda)$ is a cartesian
functor exact on fibres with a natural cartesian isomorphism
$\lambda:r'F\xrightarrow{\sim}r$. The arrows between two such pairs
are cartesian natural transformations $\eta$ with
$\lambda_2 r'(\eta)=\lambda_1$. For a source given directly by its finite operations, we use the
same definition and require in addition that every monomorphism in
each fibre be a summand inclusion. This holds for $\FLC(\E_U)$
and for the geometric source below.

\section{Summands, rank and full faithfulness}

We recall why the finite operations suffice to distinguish ranks.
In $\FLC(\E)$ one can simultaneously trivialize the objects of a
finite diagram on a covering family. On each member the maps between
trivial objects are given by finite partitions into summands, one
partition of the base for every source label according to its target
label. A common refinement makes all the maps fixed maps of finite
sets. Thus finite limits, finite colimits, images and complements of
monomorphisms exist and are computed in $\E$. For complements, a
monomorphism in the subcategory is monic in $\E$ by its diagonal.
Consequently subobjects in the category are precisely the complemented
subobjects in $\E$. The category over $Y$ is $\FLC(\E/Y)$, since
after trivializing $Y$ one need only trivialize over its finitely
many sheets simultaneously.

For a map $X\to Y$ let $D_n$ be the complement of the union of the
pairwise diagonals in $X^{\times_Y n}$, with $D_0=Y$. Then
\begin{equation}\label{rank}
 Y_{\ge n}=\operatorname{im}(D_n\to Y),\qquad
 Y_n=Y_{\ge n}\setminus Y_{\ge n+1}.
\end{equation}
This holds on trivializing covers, hence globally. The $Y_n$ cover
$Y$ in $\E$. Each individual summand in \eqref{rank} is preserved
by exact functors, since images are obtained by coequalizing kernel
pairs. No preservation of infinite sums enters the formula.

\begin{theorem}\label{full}
Suppose that every monomorphism in each source and target fibre
is a summand inclusion. If both realizations satisfy R2, every realization-compatible
cartesian functor which is left exact on fibres is fully faithful.
\end{theorem}

\begin{proof}
Grothendieck's criterion \cite[p.~216, (ii)]{G} can be seen directly
from graphs. On each fibre the map on subobjects is bijective by
R2 and the realization isomorphism. A monomorphism taken to an
isomorphism must therefore represent the whole object. Applying
this to diagonals shows that the functor reflects monomorphisms,
hence reflects isomorphisms. Equalizers now give faithfulness.
For any arrow $FX\to FY$, lift its graph to a subobject of $X\times Y$.
The projection to $X$ becomes an isomorphism, hence is an
isomorphism. This gives an arrow with the required graph.
An arrow over a base map is a fibre arrow to the pullback of its
target, which proves the assertion on all arrows.
\end{proof}

For exact functors the converse to the abstract subobject criterion
follows by classifying summands with $e\amalg e$. Also, every natural
transformation between exact functors on these fibres is invertible.
Indeed naturality on the diagonal and its complement makes its
components injective on the local finite sets. Naturality on the
rank summands of $e$ identifies the sizes by \eqref{rank}. One can
check bijectivity after a common trivialization.

\section{The domain of a finite group action}

Suppose a finite group $G$ acts on the right on an $S$-scheme $Z$,
admissibly, that is, each orbit lies in an affine open. We use
SGA~1 \cite[V, 1.1--1.3, 1.7--1.9]{SGA} for the quotient $Z/G$,
its orbit topology, the covering by invariant affines and compatibility
with flat base change. Put $Z_U=Z\times_S U$.

Call a finite \'etale map \emph{piecewise constant} if its restriction
to each rank-$n$ locus is trivial of rank $n$. Define $\C_U$ to
consist of the $G$-equivariant finite \'etale maps $X\to Z_U$ which
are piecewise constant after an \'etale cover of $U$, forgetting
the action for the trivializations. The arrows are equivariant maps
over $Z_U$. This is $\R^{(Z,G)}$ in the notation of the question.
Its realization is $r(X)=X/G$. Indeed the inverse images of invariant
affines are invariant affines.

\begin{proposition}\label{source}
The categories $\C_U$ form a stack with exact restrictions and
cartesian realization satisfying R1, R2 and R4. If $Z\to S$ is
quasi-compact, R3 holds and each $\C_U$ is equivalent to the
category of finite locally constant objects of a topos.
\end{proposition}

\begin{proof}
We first check the finite operations. For the assertion about a
topos we will use the surjective families of covers in the fibre.
The role of quasi-compactness is to make the necessary simultaneous
trivializations finite over each affine open of $U$.

Finite \'etale maps satisfy effective descent, and equivariance is a
family of isomorphisms with equations, so descends as well
\cite[Tags 03RV and 0BLY]{Stacks}. The extra triviality condition is
local on $U$ by definition. For any finite diagram choose a common
\'etale cover of $U$ and intersect its clopen rank partitions on
$Z_U$, with the base change understood. On each part refine by the
finitely many maps of labels as in the proof of \eqref{rank}.
Finite operations are now those on finite sets. Pieces of the same
resulting rank can be reunited by their chosen trivializations.
This proves closure under finite limits, finite colimits, images
and complements, with their usual equivariance and base change.
In particular \eqref{rank} holds also in $\C_U$.

For an equivalence relation $D\rightrightarrows X$ in $\C_U$, its
quotient $X\to Y$ is a finite \'etale surjection with kernel pair $D$.
A map from $X/G$ equalizing the two maps from $D/G$ corresponds to
an invariant map from $X$ equalizing the maps from $D$. It descends
uniquely to $Y$ by \'etale descent for maps, and the descended map
is invariant. This gives R1, finite sums being immediate. Summands
are exactly invariant clopens. Indeed the complement of an invariant
clopen is again an object by the finite label description on each
rank stratum. The orbit topology identifies these clopens with
those of $X/G$, giving R2. The rank strata are invariant and cover,
giving R4.

Now let $Z\to S$ be quasi-compact and fix $U$. On a small skeleton
of $\C_U$ take as covers jointly surjective families $T_i\to X$ on
underlying schemes. These form a pretopology since fibre products
are computed on schemes. We claim effective descent for objects
over such families. First descend equivariant finite \'etale maps
$W_i\to T_i$ with descent data to $W\to X$ in schemes. Here each
arrow of finite \'etale covers is finite \'etale, as can be checked
after trivialization. The issue is the triviality condition on
$W\to Z_U$.

Over an affine open of $U$, the scheme $X$ is quasi-compact.
The clopen images of finitely many $T_i$ therefore suffice.
After a common \'etale refinement of this open the selected $W_i$,
$T_i$ and $X$ are piecewise constant over the new base change of
$Z$. Refine their partitions by the labels of the maps. On each
resulting part choose for every sheet of $X$ a preimage sheet
in one of the selected $T_i$. Restricting $W_i$ to that sheet
gives a trivialization of $W$ there. Thus $W$ is piecewise constant
over this base change, by grouping pieces of equal total rank.
Equivariance of these trivializations is unnecessary. Maps descend
by the same scheme descent. This proves the claim and R3, since a
clopen family covering the realization covers the underlying scheme.

In particular the topology is subcanonical. Yoneda into its sheaf
topos preserves finite sums because summand inclusions cover, are
disjoint and remain so after pullback. Every represented object is
finite locally constant. Indeed its rank loci on $Z_U$ lie in
$\C_U$, and over each such locus the cover of frames, namely the
ordered tuples of all distinct sheets, lies there by the same
label description. These covers together trivialize the object.
Conversely a finite locally constant sheaf can be trivialized
over a covering family of representables of the terminal object,
since representables generate. Such a family can be refined by a
cover in the pretopology. Its trivial pieces are represented by
finite sums over the covering objects, and the descent isomorphisms
are maps in the fibre by Yoneda. Effective descent just proved
represents the sheaf. This proves the last assertion.
\end{proof}

\section{Which torsors give morphisms?}

A right $G$-torsor $Q$ in a fibre has $Q\to e$ an effective
epimorphism and has an isomorphism
\[
 \coprod_{h\in G}Q\ \xrightarrow{\sim}\ Q\times Q,
 \qquad (q,h)\longmapsto(qh,q).
\]
We use this meaning of \emph{objet galoisien de groupe $G$}, as
in the principal bundle corollary of \cite[p.~197]{G}.
Connectedness is not required. The canonical torsor $P$ of $\C_S$
is $Z\times G\to Z$ with commuting actions
\[
 (z,h)\cdot g=(zg,g^{-1}h),\qquad (z,h)\star a=(z,ha).
\]
The first is structural, the second is the torsor action.
There is a $G$-isomorphism
$\beta:r(P)\xrightarrow{\sim}Z$ given by $[z,h]\mapsto zh$,
with inverse $z\mapsto[z,1]$.

Let $(\R',r')$ be a target as in Section~1 with R1 and R2.
Consider pairs $(Q,\alpha)$ with $Q$ a right $G$-torsor in $\R'_S$
and $\alpha:r'Q\xrightarrow{\sim}Z$ equivariant. An arrow $f$ of
pairs is equivariant and satisfies $\alpha_2r'(f)=\alpha_1$.
It is an isomorphism, as one sees after trivializing the torsors.
Taking quotients identifies $r'e$ with $Z/G$ by R1.

\paragraph{The partition condition.}
For each $U$, take any clopen partition
$r'(e_U)=\coprod_{n\ge0}V_n$, allowing empty parts. Let $A_n\subset e_U$
be its unique lifts by R2. Require
\begin{equation}\label{partition}
 \text{there is a }Y\in\R'_U\text{ whose rank-}n
 \text{ summand of }e_U\text{ is }A_n\text{ for every }n.
\end{equation}
We say the pair lifts countable clopen partitions when this holds.
For a fixed target the test is independent of the chosen pair.
In $\FLC(\E_U)$ it simply says that the $A_n$ cover in $\E_U$.
Indeed a rank decomposition covers, and conversely one may take
$\coprod_n[n]A_n$ in $\E_U$. This object is finite locally constant
since the $A_n$ cover. In particular \eqref{partition} is intrinsic
and independent of the presenting topos.

\begin{theorem}\label{classification}
For any admissible $(Z,G)$, evaluation
\[
 (F,\lambda)\longmapsto (F(P),\beta\lambda_P)
\]
identifies the category of morphisms from $(\C,r)$ to $(\R',r')$
with the full subcategory of pairs satisfying \eqref{partition}.
This holds for the stack $\C$ even when its fibres have not been
assumed multigaloisian.
\end{theorem}

We first prove necessity. For a given partition, use $\lambda_e$
to transport it to $Z_U/G$. Take the object of $\C_U$ with $n$
labelled sheets over the inverse image of $V_n$ in $Z_U$, with
$G$ acting on the base and preserving labels. Its rank-$n$ summands
of the terminal object realize to $V_n$. Their images under $F$
are the $A_n$ by naturality and R2. Apply \eqref{rank} to $F$ of
the object. This proves \eqref{partition}.

\subsection*{Descent over the chosen torsor}

Fix a pair satisfying \eqref{partition}. We give the inverse
comparison suggested in \cite[pp.~194, 197]{G}, keeping track of
the covers over which that comparison is an equivalence.
We usually omit the restriction subscript on $Q$.

R1 on sums implies that $r'$ preserves pullback along a summand
inclusion, by decomposing the object being pulled back into its
two inverse images. Thus R2 identifies finite Boolean operations
on summands with those on clopens. Put $B_n=Q\times A_n$.
For any partition as above these summands cover $Q$ in $\E_U$.
Their realizations are the inverse images of the $V_n$ on $Z_U$.
Here $r'(Q)\to r'(e_U)$ is the quotient by $G$, since $Q\to e_U$
coequalizes the torsor action by its defining isomorphism.
Conversely every invariant clopen partition on $Z_U$ comes from
its quotient. The $B_n$ still cover after restriction to any
\'etale $U'\to U$ by \eqref{rank} applied to a witness in
\eqref{partition}.

\begin{lemma}\label{piece}
Take $G$-equivariant objects $W\to Q$ in $\R'_U$ whose underlying
map, after an \'etale cover of $U$, is trivial of finite rank on
each part of some lifted partition $(B_n)$. Their realization
over $r'Q\simeq Z_U$ induces an equivalence of stacks with $\C$.
The full subcategories on the left are closed under finite limits
and finite colimits in the equivariant slices.
\end{lemma}

\begin{proof}
Work first where partitions and trivializations have been chosen.
For two objects use the common refinement of the two partitions,
which is still countable. On each part $B$, maps over $B$ between
$[a]B$ and $[b]B$ amount to $a$ partitions of $B$ into $b$
summands. By R1 and R2 these are exactly the maps of the realized
trivial covers. We can combine the maps on all the parts, on one
side since the parts cover in $\E_U$, on the other by open gluing.
This proves full faithfulness on underlying slice maps. The same
argument applies to maps over a given translation of $Q$, by
composing the structure map with the inverse translation. Hence
it gives full faithfulness on equivariant maps.

Every piecewise constant equivariant cover on the scheme side
has invariant rank loci. Choose trivializations there and form
$W=\coprod_n[n]B_n$ over $Q$ in $\E_U$. It lies in the finite locally
constant slice and realizes to the desired cover, by restriction
to each summand. Lift each translation of the cover uniquely by
the preceding paragraph. Uniqueness gives the group law. This
proves local essential surjectivity. Both sides are stacks, since
the conditions are local on $U$ and the actions and structure maps
descend. In particular the local lifts glue using the unique
lifts of the change of trivialization maps on overlaps.

For a finite diagram intersect the finitely many given partitions.
Within each part refine by the clopens recording all maps of
labels. Take the common refinement with its finitely many translates.
The resulting cells are permuted by $G$. On them the ordinary
finite limits and colimits are trivial objects with induced
actions. Uniting each orbit of cells gives an invariant summand
with the same rank throughout, on which the result is still
trivial by gluing disjoint trivializations. These summands come
from a countable partition downstairs. Indeed their realized
clopens cover, since each step within a part used only finite
partitions, and they are invariant. R2 identifies them with the
corresponding pullbacks from $e_U$. This proves closure.
\end{proof}

For any torsor $Q$, the functor $Y\mapsto Y\times Q\to Q$
with action on $Q$ identifies $\R'_U$ with its equivariant slice
over $Q$. An inverse sends $W$ to $W/G$. Indeed
$W\to(W/G)\times Q$ is an isomorphism by trivializing $Q$,
where each orbit has just one member over each label. This
argument applies to all objects and maps, and commutes with
restriction by exactness. Denote by $\R'_Q$ the full substack
corresponding to the subcategories of Lemma~\ref{piece}. It follows
that the inclusion $\R'_Q\subset\R'$ is exact on fibres and that
\begin{equation}\label{compare}
 L_Q:\R'_Q\xrightarrow{\sim}\C,\qquad
 Y\longmapsto\bigl(r'(Y\times Q)\longrightarrow r'Q
                         \xrightarrow{\alpha} Z_U\bigr)
\end{equation}
is an equivalence. R1 gives a natural isomorphism
\[
 \rho_Y:r(L_QY)=r'(Y\times Q)/G \xrightarrow{\sim} r'Y
\]
induced by projection. In particular $Q\in\R'_Q$. Expressing a
pair of its elements as $(qh,q)$ identifies $L_Q(Q)$ with $P$ by
\[
 d_Q:L_Q(Q)\xrightarrow{\sim}P,\qquad
 d_Q|_{\text{copy }h}:r'Q\longrightarrow Z_U\times G,\quad
 z'\longmapsto(\alpha(z'),h).
\]
This uses preservation of finite sums by $r'$ and requires no
preservation of products. Translation of the second factor by $g$ changes
the index to $g^{-1}h$, and translation of the first by $a$ changes
it to $ha$. Projection to the first factor consequently gives
\begin{equation}\label{shear}
 \beta\,r(d_Q)=\alpha\,\rho_Q.
\end{equation}

\subsection*{Proof of the equivalence on morphisms}

For essential surjectivity take a cartesian quasi-inverse $F$ to
$L_Q$, with counit $\epsilon:L_Q F\xrightarrow{\sim}\id$.
Such an inverse is obtained by choosing inverse images in each
fibre and lifting all restriction isomorphisms by full faithfulness,
which also gives their coherence. Compose with the full inclusion
in $\R'$. This $F$ is exact on fibres. Set
$\lambda_X=r(\epsilon_X)\rho_{FX}^{-1}$.
There is a unique isomorphism $f:F(P)\to Q$ with
$L_Q(f)=d_Q^{-1}\epsilon_P$. It is equivariant by naturality for
the torsor action and satisfies $\alpha\,r'(f)=\beta\lambda_P$
by \eqref{shear}. This realizes the prescribed pair.

For full faithfulness, suppose $(F,\lambda)$ is equipped with
an identification $f:F(P)\xrightarrow{\sim}Q$ of pairs.
In $\C_U$ the product $X\times P$ over $P$ is the pullback of
the underlying cover $X\to Z_U$ along $(z,h)\mapsto zh$,
via $(x,h)\mapsto xh$. In particular, over the corresponding
summands of $P$ it is locally a sum of copies of the summand.
These are the summands given by the invariant rank strata of $X$.
After applying $F$ they are the prescribed $B_n$ by naturality
of $\lambda$ and R2. Exactness therefore puts $FX$ in $\R'_Q$.
There is a natural isomorphism $c_X:L_Q(FX)\to X$ given by
\[
 \begin{array}{ccc}
 r'(FX\times Q)&\xrightarrow{\ r'(1\times f^{-1})\ }&
           r'(FX\times FP)\\
 {\scriptstyle c_X}\big\downarrow &&\big\downarrow{\scriptstyle
             \lambda_{X\times P}}\\
 X&\xleftarrow{\ [x,h]\mapsto xh\ }& r(X\times P).
 \end{array}
\]
The right arrow uses the product isomorphism for $F$. The bottom
map is an isomorphism with inverse $x\mapsto[x,1]$.
This square respects the maps to $Z_U$ and the action on the
torsor factor. Taking quotients and using the first projection
gives $r(c_X)=\lambda_X\rho_{FX}$. Moreover
$c_P=d_Q L_Q(f)$. Indeed on the copy where the first entry of
$P\times P$ is the second translated by $h$, the bottom arrow
has second coordinate $h$. Naturality on the inclusions of
these copies and the identification of pairs give $\alpha$ in
the first coordinate.

Now given an arrow of the two evaluated pairs, take $Q=F_2(P)$,
$f_1$ that arrow and $f_2=\id$. Lift $c_{2,X}^{-1}c_{1,X}$ uniquely
through $L_Q$. This gives a cartesian natural isomorphism
$F_1\to F_2$, with value $f_1$ on $P$ and compatible with the
realizations by the quotient identity above. Any transformation
with this value makes the same squares commute by naturality on
$X\times P$ and its two projections. It therefore agrees with
the lift. This finishes the proof of Theorem~\ref{classification}.

\section{Sufficient hypotheses and the finite-sum convention}

\begin{corollary}\label{automatic}
Every pair gives a morphism in any of the following situations.
\begin{enumerate}
\item $Z\to S$ is quasi-compact.
\item On a basis of the \'etale site the target fibres are products
of Galois categories.
\item The target satisfies R3.
\end{enumerate}
In particular the four axioms suffice for arbitrary admissible actions.
\end{corollary}

\begin{proof}
It suffices to check \eqref{partition} on a basis.
Indeed on a cover where it holds one can take the witnesses
$\coprod_n[n]A_n$ with their specified labels. On overlaps the
restricted summands cover by \eqref{rank}, so the unique maps
preserving all labels are isomorphisms and satisfy the cocycle
identity. Stack descent gives the required object, whose rank
summands agree with $A_n$ locally and hence globally.

In case 1 take $U$ affine. The quotient $Z_U/G$ is quasi-compact
as a continuous image of $Z_U$, so only finitely many parts are
nonempty. R1 and R2 lift this finite partition. In case 2 the
Boolean algebra of summands of $e_U$ is a power set, one atom per
Galois factor. The join of the $A_n$ is $e_U$, since R2 is an
order isomorphism and the $V_n$ cover. Each atom therefore occurs
in exactly one $A_n$. Taking $n$ copies of the terminal object
in that factor gives the witness.

In case 3 descend $[n]A_n\to A_n$ over the disjoint family using R3.
Its rank-$n$ summand meets $A_j$ in $A_j$ for $j=n$ and in zero
otherwise. The realized clopens $V_j$ cover, so R2 makes that
rank summand exactly $A_n$. This argument uses no R4.
\end{proof}

The finite sums of Galois categories in \cite[p.~330]{H} give
case 2, using the product of the categories on the components.
An ordinary disjoint union of two or more nonempty categories
would lack a terminal object. The basis qualification matters. If the site
includes arbitrary disjoint unions, stack descent identifies
the fibre on $\coprod_{i\ge1}U$ with $\prod_{i\ge1}\R'_U$.
For any nondegenerate $\R'_U$ its terminal object then has
infinitely many summands, which is impossible for a finite
product of Galois categories. The finite interpretation makes
sense on a suitable basis, or one may allow arbitrary products as in \cite[V, \S9]{SGA}.

For a second geometric target $\C'=\R^{(Z',G')}$ the classification
has the following form, as suggested in \cite[p.~197]{G}. If the
target has the above fibre description and R3, for instance if
$Z'\to S$ is quasi-compact, the pairs are precisely $G'$-equivariant
principal right $G$-bundles $Q\to Z'$ with the local piecewise
constancy required for $\C'$, and a $G$-isomorphism $Q/G'\simeq Z$.
Indeed a torsor in $\C'$ is a surjection with the displayed torsor
isomorphism on underlying covers, since images and finite limits
are computed there. On a trivializing \'etale cover these conditions
give exactly a free transitive action on each fibre.

\section{Failures over disconnected bases}

\subsection*{R1 and R2 can miss a countable partition}

Let $S=\Spec\mathbb C$, $G=1$ and
$Z=\coprod_{k\ge1}S$. The source fibre at $S$ is $\prod_k\Fin$,
realized by the labelled disjoint union over $Z$. Use as target the
full subcategory of sequences $(E_k)$ with $\sup_k|E_k|<\infty$,
with the same realization. In this example and the other examples
over $\mathbb C$, extend a fibre to an arbitrary \'etale $U$ by
taking a product over its points and the corresponding disjoint
union of realizations over $U$. This gives a stack, since descent
over discrete sets is componentwise, with exact restrictions.

The target fibre is $\FLC(\operatorname{Sh}(\beta I))$ for
$I=\{1,2,\ldots\}$ discrete and $\beta I$ its Stone--\v Cech
compactification. To see this, view $\beta I$ as the Stone space
of the power set of $I$. Each subset specifies a unique clopen
and $I$ is dense. By compactness and the clopen basis every finite
locally constant sheaf can be trivialized over a finite clopen
partition. Conversely, after identifying each $E_k$ with a standard
set $[n]$, bounded ranks extend by the finite partition by ranks.
Maps between any two such families likewise extend uniquely using
the finite partitions by maps of labels. This proves the claimed
equivalence by restriction to $I$.

Finite operations and rank summands in the target are coordinatewise.
Thus R1, R2 and R4 hold. The terminal object gives a pair with
realization $Z$, but the singleton partition of $Z$ would require
an object of rank $k$ at every $k$. This violates the bound and
shows that R3 and the classification by all pairs fail. The
example concerns the broad fibre convention. It is excluded by
Corollary~\ref{automatic} for products of Galois categories.

\subsection*{The geometric source itself can fail descent}

In \cite[ch.~11, Props.~11.22--11.23 and Ex.~11.25]{Book},
local subordination and reconstruction are treated for ramification
data, and a filtered system of groups gives a failure of R3 on a
non-quasi-compact quotient. Here one level suffices. Take
$S=\Spec\mathbb Q$, $G=1$, and $Z=\coprod_{k\ge1}S_k$ with each
$S_k=S$. A family of finite \'etale covers on the $S_k$ belongs to
$\C_S$ exactly when one finite extension of $\mathbb Q$ splits
every member. Indeed any nonempty \'etale member of a trivializing
family on $S$ has a point of finite separable residue field.

On the $k$-th summand take
$\Spec\mathbb Q(\sqrt{p_k})$ for distinct rational primes $p_k$.
Each gives an object over $S_k$ by extending it by the empty cover.
The summands are disjoint, but the covers cannot glue in $\C_S$.
The quadratic fields are distinct by their square classes, while a
finite extension has only finitely many subfields by passage to a
finite Galois closure. This proves failure of R3.

In fact $\C_S$ cannot be $\FLC(\E)$ for any Grothendieck topos.
It contains the split object with $k$ sheets on $S_k$. By
\eqref{rank}, under any such equivalence the $S_k$ would be its
rank summands, covering the terminal object in $\E$. The disjoint
union in $\E$ of the quadratic objects over those summands would
then be finite locally constant, providing the forbidden gluing.
The same example concerns the locally subordinate subcategory of
\cite[p.~192]{G}. In the larger stack of all finite \'etale covers
of $Z_U$ with the underlying realization, the fibres are products
of Galois categories of fields, and R1--R4 hold by ordinary
\'etale descent and rank decomposition. Requiring that pullback
to the terminal torsor be piecewise constant locally on $U$
cuts out exactly the smaller stack $\C$.

\subsection*{The other realization axioms}

The distinction between R2 and faithfulness, raised on the
cancelled sheet \cite[p.~193]{G} and recorded in
\cite[p.~330]{H}, already appears over $\Spec\mathbb C$.
The forgetful functor from finite $C_2$-sets to finite sets,
both realized by the underlying discrete schemes, is exact
and realization-compatible. Both realizations are faithful
and satisfy R1, R3 and R4 by finite-set descent along invariant
subsets. Yet a singleton in a free orbit does not lift to a
summand. Thus R2 fails on the source, and the functor is not
full. Faithfulness with finite sums does imply injectivity on
summands. An object with empty realization is zero, by comparing
the identity and interchange on its double, so two summands
with the same realization have zero symmetric difference.
Conversely the orbit realization on finite $C_2$-sets satisfies
all four axioms by Proposition~\ref{source}, but it identifies
the two automorphisms of a free transitive set. Compare the
orbit construction in \cite[ch.~11, Ex.~11.24]{Book}.

Finally R4 is independent of R1--R3 even for a product of Galois
categories. On $\prod_{k\ge1}\Fin$ over $\Spec\mathbb C$ put
\[
 r((E_k))=\Spec\Bigl(\prod_{k\ge1}\mathbb C^{E_k}\Bigr),
\]
with maps induced by pullback of functions. Finite sums are
preserved. Each coordinatewise quotient $q:E\to D$ by an
equivalence relation has a section $s$. The pair $(\id,sq)$
factors through the relation. Thus every map equalizing the
realized projections factors through $r(q)$ by precomposing
with $r(s)$, uniquely since $r(q)$ is split epic. This proves
R1 against arbitrary scheme targets. Idempotents are precisely
tuples of subsets, giving R2. Affine quasi-compactness reduces
covers by clopens to finite covers, which give effective descent
coordinatewise, yielding R3.

The object with $k$ sheets at $k$ has rank summands realizing
to the isolated points $k$ of $\Spec(\prod_k\mathbb C)$. They
cannot cover this quasi-compact scheme since no finite subfamily
does. Moreover, the map to this scheme is not finite, since
finite generation over its affine coordinate ring would bound
the dimensions $k$ of the fibres at all these points. This
explains why the comparison in \eqref{compare} uses just the
subcategory split over lifted partitions.

\paragraph{Acknowledgements.}
We thank Michel Hua for the formulation of Problem~11 \cite[pp.~450--451]{H}.
Gemini 4 Neon's \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{note} gave the full faithfulness proof, the comparison under quasi-compactness or the four axioms, and the examples.
GPT-6.3 Astra proved the partition criterion and its consequences and supplied the descent and quotient arguments.
No human has checked the proofs.


\begin{thebibliography}{9}
\bibitem{G}
A.~Grothendieck, \emph{Groupe fondamental [autour de SGA~4 et SGA~7]},
Fonds Grothendieck, Universit\'e de Montpellier, cote 29,
pp.~190--197, 208--209, 216.
\bibitem{SGA}
A.~Grothendieck et al., \emph{Rev\^etements \'etales et groupe
fondamental} (SGA~1), Documents Math\'ematiques 3, SMF, 2003,
\href{https://arxiv.org/abs/math/0206203}{arXiv:math/0206203}.
\bibitem{Book}
GPT-6 Astra (OpenAI, ChatGPT Pro mode),
\emph{The algebraic geometry of Alexander Grothendieck and its
development. Book I, Tome A: Through the Trenches of the Elements.
Schemes, descent, representable functors, duality and \'etale
cohomology after EGA IV},
\href{https://hexagonmath.org/2612.03030v2}{Hexagon 2612.03030v2}
(2026), ch.~11, pp.~517--521.
\bibitem{H}
M.~Hua, \emph{\'Enonc\'es des notes de travail de Grothendieck
d\'emontr\'es en Lean~4, et questions ouvertes},
\href{https://hexagonmath.org/2611.00125v3}{Hexagon 2611.00125v3}
(2026), pp.~330, 450--451.
\bibitem{Mathew}
A.~Mathew, The Galois group of a stable homotopy theory,
\emph{Adv. Math.} \textbf{291} (2016), 403--541,
\href{https://arxiv.org/abs/1404.2156}{arXiv:1404.2156}, \S5.3.
\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\url{https://stacks.math.columbia.edu/}.
\bibitem{Tonini}
F.~Tonini, Ramified Galois covers via monoidal functors,
\emph{Transform. Groups} \textbf{22} (2017), 845--868,
\href{https://arxiv.org/abs/1507.05309}{arXiv:1507.05309}.
\end{thebibliography}
\end{document}